\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Vertex-disjoint open arms in the critical random-cluster model on the square lattice},
pdfauthor={Yan Ru Pei},
pdfkeywords={random-cluster model, backbone exponent, monochromatic arms, four-state Potts model, conformal loop ensemble}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CLE}{\mathrm{CLE}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Vertex-disjoint open arms in the critical\\ random-cluster model on the square lattice}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25765854}{\nolinkurl{https://doi.org/10.5281/zenodo.25765854}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle

\begin{abstract}
Two edge-disjoint open paths can meet at a vertex through which every open path must pass.
For the critical square-lattice random-cluster model with \(1\le q<4\), we show that, in the plane, given two edge-disjoint open arms from radius \(1\) to \(2R\), the probability of failing to find two vertex-disjoint ones from \(m\) to \(R\) for large \(m\) and \(R\ge 2m\) is at most \(Cm^{-\alpha}\) for some \(\alpha>0\).
The proof uses a six-arm estimate at a compulsory vertex and a circuit around it to retain the probability of the conditioning event.
Thus the two notions of disjointness give comparable probabilities for fixed inner radius. Identifying their exponent uses a disputed whole-plane convergence theorem of OpenAI.
At \(q=4\) we show that every fixed feasible number of vertex-disjoint open arms has the one-arm exponent \(1/8\). Here we use convergence to simple disjoint loops and the exclusion of multiple approximations to the same loop. The exponent results hold in the plane and in boxes with free boundary conditions.
\end{abstract}

\section{Open arms across an annulus}

Consider the nearest-neighbour random-cluster model on \(\Z^2\) with
\(1\le q\le4\) and \(p=\sqrt q/(1+\sqrt q)\).
Write \(\phi\) for the critical plane law and \(\phi^0_D,\phi^1_D\) for the free and wired laws in a finite graph \(D\).
All paths use actual edges, even with wired boundary conditions.
Put \(\Lambda_a(x)=\{y\in\Z^2:\|y-x\|_\infty\le a\}\), with centre \(0\) omitted, and write \(\partial\Lambda_a\) for the vertices of norm \(a\).
Radii are integers unless indicated otherwise.

In the graph induced by \(a\le\|x\|_\infty\le b\), \(1\le a<b\), let
\(V_k(a,b)\) denote the event of \(k\) mutually vertex-disjoint open paths between the two boundary squares.
Their endpoints on each square must be distinct.
Write \(E(a,b)\) for two edge-disjoint open paths between the same squares, with common vertices allowed, including endpoints.
Set \(H(a,b)=V_1(a,b)\). Equivalently, \(H(a,b)\) asks that \(\Lambda_a\) be connected to \(\partial\Lambda_b\) in \(\Lambda_b\).
Indeed, one may start at the last visit to \(\Lambda_a\) before the first visit to \(\partial\Lambda_b\). This restriction preserves either kind of disjointness.

\begin{theorem}[Two open arms below four]\label{th:two}
Fix \(1\le q<4\). There are \(C<\infty\), \(\alpha>0\) and \(m_0\) depending only on \(q\) such that for \(m\ge m_0\) and \(R\ge 2m\),
\begin{equation}\label{eq:relative}
 \phi\bigl(V_2(m,R)^c\mid E(1,2R)\bigr)\le C m^{-\alpha}.
\end{equation}
For every fixed \(r\ge2\), as \(R\to\infty\),
\begin{equation}\label{eq:compare}
 \phi^0_{\Lambda_{2R}}\bigl(V_2(r,R)\bigr)
 \asymp \phi\bigl(V_2(r,R)\bigr)
 \asymp \phi\bigl(E(r,R)\bigr),
\end{equation}
with constants depending only on \(q,r\).
\end{theorem}

Jacobsen and Zinn-Justin \cite[Section~4.2]{JZ1} asked whether allowing vertex contacts changes the exponent for square-lattice bond percolation, the case \(q=1\), and tested the question by transfer matrices. They also studied \(k\)-connected parts of percolation clusters through disjoint annular paths \cite[pp.~1--3]{JZ2}.
Here \eqref{eq:relative} compares the two events on the same configuration, without a scaling limit.

Nolin, Qian, Sun and Zhuang computed the backbone exponent for triangular-lattice site percolation \cite{NQSZ} and described the general random-cluster formula under a scaling limit assumption \cite[Section~4]{NQSZ2}.
To give the exponent, put \(\kappa=4\pi/\arccos(-\sqrt q/2)\) and let \(\xi(\kappa)\) be the bubble exponent of Nolin, Qian, Sun and Zhuang \cite[(1.6), Theorem~1.5]{NQSZ}.
For an elementary description, set \(u(x)=\sqrt{\kappa x/2+(1-\kappa/4)^2}\).
The solutions in \((0,1-2/\kappa)\) of
\[
  u(x)\sin(8\pi/\kappa)=\sin\bigl(8\pi u(x)/\kappa\bigr)
\]
are \(1-\kappa/8\) and \(\xi(\kappa)\), coinciding at the unique \(\kappa\in(4,8)\) with \(\tan(8\pi/\kappa)=8\pi/\kappa\).

\begin{corollary}[Backbone exponent]\label{cor:exp}
Assume the convergence in law of all critical plane interface loops to nested whole-plane \(\CLE_\kappa\) as the mesh tends to zero, with the spherical matching of unoriented loops of \cite[Theorem~1.1(ii)]{OAI}.
Then each probability in \eqref{eq:compare} is \(R^{-\xi(\kappa)+o(1)}\).
\end{corollary}

This follows from \eqref{eq:compare} and the edge-disjoint theorem of \cite[Theorem~1]{Backbone}.
The convergence input is from the OpenAI Math Release preprint commonly labelled 223a.
Jardine \cite{Jardine} disputes the derivation of the power saving in (9.7) of \cite{OAI} for mixed differences. The response in \cite[Section~1]{Backbone} explains where the differences enter. The issue concerns the proof and remains disputed.
We take the input as given only in Corollary~\ref{cor:exp}.

\begin{theorem}[Any fixed number of open arms at four]\label{th:four}
Let \(q=4\), \(p=2/3\) and fix \(k\ge1\).
For every fixed even integer \(B\ge4\), as \(n\to\infty\) through even integers,
\begin{equation}\label{eq:fixed}
 \phi\bigl(H(n/2,4Bn)\setminus V_k(n,2Bn)\bigr)\longrightarrow0 .
\end{equation}
For each fixed \(r\ge2\) with \(k\le8r\), as \(R\to\infty\),
\begin{equation}\label{eq:k}
 \phi\bigl(V_k(r,R)\bigr)=R^{-1/8+o(1)},\qquad
 \phi^0_{\Lambda_{2R}}\bigl(V_k(r,R)\bigr)=R^{-1/8+o(1)} .
\end{equation}
\end{theorem}

The bound \(8r\) is the number of vertices on the inner square.
Chen et al.\ \cite[Theorem~1.2, (1.7)]{Chen} give the exponent \(1/8\) for a single arm from the origin in the plane.
Their two-arm event in (1.8) has one primal and one dual arm, with exponent \(1/2\).
All arms in \eqref{eq:k} are primal and may lie in one cluster.
For two arms, the exponent \(1/8\) is consistent with numerical work on the dilute four-state Potts and Baxter--Wu models by Deng, Bl\"ote and Nienhuis \cite[Figures~8--9]{DBN} and with the backbone dimension \(15/8\) discussed by Fang, Ke, Zhong and Deng \cite[Table~VI]{Fang} for the \(\mathrm O(2)\) loop model.
For three arms, Cai's candidate exponent \cite[Appendix~B, after (B.6)]{Cai} tends to \(1/8\) as \(\kappa\downarrow4\).
The proof at \(q=4\) works directly at this parameter. It uses recent preprints on loop convergence and the one-arm probability, independently of \cite{OAI}. It gives no slowly varying factor.

\paragraph{How a crossing can fail to split.}
By Menger's theorem a failure of vertex disjointness gives a small set of vertices hitting every crossing. Below four, a single such vertex on two longer edge-disjoint paths forces six arms in a particular order. To estimate their probability \emph{relative} to the longer crossing event we fill a box about the vertex and recover the longer crossings by routing around the box.
For triangular-lattice site percolation Beffara and Nolin \cite[Section~4]{BN} relate bounded cuts to chains of nearly touching loops. See also the analysis of pinches in \cite[Lemma~2.3]{NQSZ}.
At four we group the vertices of a bounded separator according to their limiting positions. A group essential to the separation forces four interface strands to run from a vanishing neighbourhood of one point to a fixed distance. Simplicity and disjointness of the limiting loops exclude this, once one knows that two discrete loops cannot converge to the same loop.
The resulting estimate \eqref{eq:fixed} has no rate. We iterate at large fixed \(B\) so that the cost of joining the crossings has arbitrarily small effect on the exponent.

\section{A compulsory vertex below four}

\subsection{Crossings, boundary conditions and cuts}

The following estimates hold for \(1\le q\le4\).
For the plane law, positive association, the spatial Markov property and comparison in the boundary condition we use \cite{DST,Grimmett}.
By Duminil-Copin, Manolescu and Tassion \cite[(2.4)]{DMT}, for every event \(A\) on edges of \(\Lambda_s(v)\), every boundary condition \(\zeta\) on \(D=\Lambda_{2s}(v)\) and a constant \(h=h(q)>0\),
\begin{equation}\label{eq:mix}
 h\phi^0_D(A)\le\phi^\zeta_D(A)\le h^{-1}\phi^0_D(A).
\end{equation}
Conditioning on all edges outside the induced edge set of \(D\) and averaging gives the same bounds on \(\phi(A)\). Thus for any event \(F\) on those outside edges,
\begin{equation}\label{eq:decouple}
 \phi(A\cap F)\le h^{-2}\phi(A)\phi(F).
\end{equation}
This applies also when \(A\) is neither increasing nor decreasing.

The rectangle crossing bound of Duminil-Copin and Manolescu \cite[Theorem~2.1]{DM} applies at all scales with a buffer proportional to the side lengths, uniformly in the boundary condition. In particular, an open circuit around the inner square in an annulus of fixed ratio has probability bounded below for all sufficiently large scales. Take four overlapping strips strictly between the rims, two horizontal and two vertical, and require lengthwise crossings. At each corner the crossings meet and the union contains a circuit. The strips admit proportional buffers inside the annulus, so the bound holds also conditionally on its exterior by positive association and the spatial Markov property.

We use both forms of Menger's theorem. For edge disjointness contract the two terminal sets separately. For vertex disjointness add a new source and sink joined to all vertices of the respective terminal sets. Internal vertices of the augmented paths include the original endpoints. Thus \(V_k(a,b)\) holds exactly when deletion of any set of at most \(k-1\) vertices, even on the boundary squares, leaves a crossing.

\subsection{The order of the six arms}

A dual-open edge of \(\Z^2+(\tfrac12,\tfrac12)\) crosses a closed primal edge.
For \(v\in\Z^2\) and integers \(1\le a<b\), a self-avoiding arm about \(v\) runs from distance at most \(a\) to distance greater than \(b\), with intermediate distances in \((a,b]\), in the sup norm on either lattice.
Take the portion between the two squares centred at \(v\) of generic real radii
\(a^\circ\in(a+\tfrac14,a+\tfrac12)\), \(b^\circ\in(b+\tfrac14,b+\tfrac12)\).
It is a cross-cut, a simple arc joining the rims with its interior strictly between them.
Let \(S(v;a,b)\) require two dual-open arms with disjoint cross-cuts and, in each sector between these cuts, the cross-cuts of two edge-disjoint open arms. The two open arms in a sector may meet at vertices.

For \(1\le q<4\) we use
\begin{equation}\label{eq:six}
 \phi(S(v;a,b))\le C(a/b)^{2+\alpha},\qquad \alpha=\alpha(q)>0 .
\end{equation}
Here the precise event matters. In \cite[Appendix~C]{Backbone}, the first part of the proof of Lemma~C.4(ii) takes exactly these two dual cuts and two open arms per sector and gives the four interface strands of Definition~C.3 at \emph{the same radii} \(a,b\).
Indeed, the strands on the two outer sides of a pair cannot run along opposite sides of a common open edge, since then both arms would have to use it.
Proposition~C.11 there gives \eqref{eq:six}, increasing \(C\) for \(b<a+4\).
The colour exchange and shifts to \(a+1,b-1\) later in that proof concern the reversed colours. We use the sector argument directly, without imposing the extra restrictions of the event \(A^\diamond\) in that lemma.

\begin{lemma}\label{lem:vertex}
Suppose \(E(1,2R)\) holds and \(v\) belongs to every open crossing of the closed annulus \([m,R]\), where \(1<m<R\). Put \(t=\|v\|_\infty\).
Then \(S(v;a,b)\) holds whenever \(1\le a<b<\min(t-1,2R-t)\).
\end{lemma}

\begin{proof}
Every path from \(\Lambda_1\) to \(\partial\Lambda_{2R}\) in the box contains a middle crossing. Thus deleting \(v\) kills every such open connection.
Take two simple edge-disjoint open paths witnessing \(E(1,2R)\), stopped on their first hit of the outer square. Their two incoming and two outgoing bonds at \(v\) exhaust its four bonds.

In \(\Lambda_{2R}\) with \(v\) deleted let \(C\) be the vertices reachable along open edges from any vertex of \(\Lambda_1\).
The set \(C\) is connected as a lattice set since it contains the whole inner box, and it misses \(\partial\Lambda_{2R}\).
The prefixes before \(v\) belong to \(C\). Both suffixes after \(v\) avoid \(C\), since they lead to the outer square.
Consequently the only open bonds of the edge boundary of \(C\) in the full lattice are the two incoming bonds.

These bonds are adjacent around \(v\). Indeed, join their neighbours by a simple lattice path in \(C\) and close it through \(v\). The outgoing neighbours are connected off this polygon by the suffixes and a portion of \(\partial\Lambda_{2R}\), used here only as a geometric curve.
Opposite incoming bonds would put them on different sides of the polygon.

The duals of the edge boundary form a finite even graph by parity around each square face. Split its edges into simple cycles. Some cycle \(\Gamma\) surrounds \(0\), since a lattice ray along an axis from \(0\) crosses the graph an odd number of times.
It encloses all of \(C\) by lattice connectivity, and lies in the square of radius \(2R-\tfrac12\).
Each path must cross \(\Gamma\), and can do so only on its incoming bond.
Thus \(\Gamma\) contains the two corresponding sides of the unit dual square about \(v\), consecutive by simplicity.
Replace them by the diagonal joining their free ends through \(v\). This gives a simple polygon \(J\). Its remaining dual edges are dual-open, and its diagonal separates the incoming pair from the outgoing pair.
The four halves of the two primal paths, run from \(v\), meet \(J\) only at \(v\).

Stop these four paths and the two directions of \(J\) at their first hits of the square of radius \(b^\circ\) about \(v\).
The four path terminals are farther away. Also \(\Gamma\) encloses \(0\) outside this square, and the modification lies inside, so \(J\) must exit.
The two pieces of \(J\) form a simple chord of the square. The incoming pair ends on one boundary arc cut out by the chord, the outgoing pair on the other. All four tips are distinct because the paths are edge-disjoint and the hits lie inside edges.

On each of the six pieces take the last hit of the square of radius \(a^\circ\) before the outer hit. This removes the diagonal and leaves disjoint dual cross-cuts. They split the annulus into two sectors, as one sees by cutting along the first arc and then along the second. Each primal cut stays in the sector of its outer tip.
Extending each cut to the incident lattice vertices gives the claimed arms. Indeed, an edge crossing the square of radius \(j^\circ\) has endpoint distances \(j,j+1\) on the primal lattice and \(j-\tfrac12,j+\tfrac12\) on the dual.
The colours of the inner hits give the cyclic word \(011011\) with \(0\) denoting a dual arm.
\end{proof}

\subsection{Keeping the cost of the long crossing}

\begin{proof}[Proof of Theorem~\ref{th:two}]
Write \(E_R=E(1,2R)\).
On \(E_R\setminus V_2(m,R)\) there is at least one middle crossing and hence, by Menger, a compulsory vertex \(v\) with \(m\le t=\|v\|_\infty\le R\).
Take \(s=\lfloor t/32\rfloor\), \(L=\lfloor s/2\rfloor\) and \(m\) sufficiently large.
Lemma~\ref{lem:vertex} gives \(S_v=S(v;1,L)\), of probability at most \(Ct^{-2-\alpha}\) by \eqref{eq:six}.
All witness edges, including those crossed by the dual arms, lie in \(\Lambda_{L+2}(v)\subset\Lambda_s(v)\).
The event \(S_v\) is local, although the choice of \(v\) may depend on the whole configuration.

Let \(F_v\) be the event \(E_R\) tested after opening all edges of \(\Lambda_{2s}(v)\).
It contains \(E_R\) and depends only on the outside edges.
Let \(C_v\) ask for a simple open circuit surrounding \(\Lambda_{3s}(v)\) in \(\Lambda_{6s}(v)\).
This whole box lies strictly between the terminal squares, since \(t-6s>1\) and \(t+6s<2R\). We claim that
\[
 F_v\cap C_v\subset E_R .
\]
Delete any one edge. At least one of the two paths in the filled configuration avoids it.
If the path uses an artificially opened edge, it hits the circuit before its first such edge and after its last. Replace everything between its first and last circuit contacts by an arc of the circuit avoiding the deleted edge. This is possible even if the edge was on the circuit. The resulting walk uses only genuinely open edges.
The edge form of Menger proves the claim.

Both \(F_v\) and \(C_v\) are increasing, so positive association gives \(\phi(E_R)\ge c\phi(F_v)\).
By \eqref{eq:decouple},
\[
 \phi(S_v\cap E_R)\le h^{-2}\phi(S_v)\phi(F_v)
 \le C t^{-2-\alpha}\phi(E_R).
\]
There are \(8t\) vertices at radius \(t\). Summing gives \eqref{eq:relative} since \(\sum_{t\ge m}t^{-1-\alpha}\le C m^{-\alpha}\).

Fix \(m>r\) so large that \(\phi(V_2(m,R))\ge\phi(E_R)/2\) for \(R\ge2m\).
Require also that the perimeter of \(\Lambda_m\) and the two horizontal segments from \((\pm r,0)\) to \((\pm m,0)\) be open.
This costs a fixed factor \(g>0\) by positive association and the one-edge conditional lower bound \(p/(p+q(1-p))\).
After any one vertex deletion, an intact segment and an intact outer crossing both meet the still connected perimeter. Hence \(V_2(r,R)\) holds.
This circuit gluing by deletion is the argument of Nolin et al.\ \cite[Appendix~A, Figure~15]{NQSZ}, here with a fixed inner extension.
By \eqref{eq:mix} and monotonicity,
\[
 \tfrac12 hg\,\phi(E_R)\le\phi^0_{\Lambda_{2R}}(V_2(r,R))
 \le\phi(V_2(r,R))\le\phi(E(r,R)).
\]

In the notation of \cite{Backbone}, \(\pi(a,b-1)=\phi(E(a,b))\) for \(b\ge a+2\).
The paths defining \(\pi\) end outside \(\Lambda_{b-1}\), so the identity follows by trimming at the first hit of \(\partial\Lambda_b\).
Lemma~6.1(Q-f) of \cite{Backbone} compares \(\pi(a,b)\) with \(\pi(a',b')\) for \(a\le a'\le2a\), \(b/2\le b'\le b\), \(a'\le b'\).
A bounded number of inner steps and two outer steps compare \(\pi(1,2R-1)\) with \(\pi(r,R-1)\).
This proves \eqref{eq:compare}.
\end{proof}

\section{Splitting a crossing at four}

\subsection{Which convergence of loops is needed?}

We work in the plane at \(q=4\).
Draw the medial interfaces as disjoint curves by rounding the two turns at each medial vertex. Equivalently one may trace boundaries of thin neighbourhoods of the primal vertices and open edges. The primal open paths and the dual-open paths are on opposite sides of the interfaces. Neither kind of path crosses an interface. These drawings of the loops differ by at most a constant times the mesh in uniform distance up to reparametrization.

Hansen and Manolescu \cite[Corollary~1.3]{HM} give convergence in law of the square-lattice loops at all levels to nested full-plane \(\CLE_4\) in the Camia--Newman distance. It uses the domain result of Averous, Duminil-Copin, He, Lammers and Manolescu \cite[Theorem~1.2]{ADHLM}, for which increasing squares with uniformly approximated boundaries suffice here. The passage from the limiting closed set to individual loops needs care. For the argument excluding two holes bounded by the same contour see \cite[(20.3), Proposition~20.4]{Endpoint}. That preprint also states the plane limit in Corollary~20.5. These results are from unrefereed preprints. We take the following precise consequence of the square-lattice plane limit and the estimates of \cite{Orbit} as given.

From any sequence of meshes tending to zero we can extract a subsequence and couple the configurations to one nested full-plane \(\CLE_4\) as follows.
Almost surely, simultaneously for every rational \(M\ge4\) and rational \(0<\epsilon\le1\), eventually all discrete loops contained in the Euclidean ball \(B(0,M-1)\) of diameter at least \(2\epsilon\) are matched injectively to limit loops in \(B(0,M)\) of diameter at least \(\epsilon\).
The matching errors tend to zero in uniform distance up to reparametrization and reversal. The limit loops are pairwise disjoint Jordan curves and only finitely many qualify for each \(M,\epsilon\).

For this formulation see \cite[Setup~5.1, Propositions~5.2 and~6.1]{Orbit}. The coupling uses a subsequence with summable error probabilities, gluing the couplings over the common limit. The countable choice of thresholds allows a positive diameter to be selected afterwards.
The two-sided curve approximation in \cite[footnote~2]{ADHLM} alone would allow several discrete loops to approximate one limiting loop.
The extra input in \cite[Proposition~4.3]{Orbit} bounds the chance that a large loop has a large child close to a specified extremal point of the parent. Two approximations to a Jordan curve would be nested, forcing such a child between them. This is how Proposition~6.1 there gives injectivity.

\subsection{A bounded separator forces four interface strands}

\begin{proof}[Proof of \eqref{eq:fixed}]
For \(k=1\) the difference of events is empty by trimming.
Fix \(k\ge2\) and \(B\). Suppose the probability on the left of \eqref{eq:fixed} is at least \(\eta>0\) along a sequence.
Choose \(L>5B\) so large that with probability at least \(1-\eta/2\) there is an open circuit surrounding \(\Lambda_{5Bn}\) inside \(\Lambda_{Ln}\). Indeed, by successive conditioning in disjoint annuli of ratio two, the probability of no circuit in \(l\) such annuli is at most \((1-c)^l\).
Every interface meeting the continuous square \([-4Bn,4Bn]^2\) is then confined by this circuit.

Scale by \(1/n\) and take the coupled subsequence above. On every tail of this subsequence the probability that a failure in \eqref{eq:fixed} occurs together with the circuit at some index is at least \(\eta/2\). By continuity from above the same lower bound holds for infinitely many occurrences.
Fix such an outcome satisfying the almost sure matching assertions and restrict to these indices.

\emph{Grouping the deleted vertices.}
In \([n,2Bn]\) there is a set of at most \(k-1\) vertices meeting every crossing. Its deletion also destroys the longer connection from \(\Lambda_{n/2}\) to \(\partial\Lambda_{4Bn}\) in \(\Lambda_{4Bn}\).
Pass to a subsequence along which the number of vertices is constant and all their scaled positions converge. Group together those with the same limit. The distinct limits are separated from each other and from both terminals of the longer connection.

Choose an inclusion-minimal collection of groups whose deletion destroys this connection, and distinguish one of its groups. By a further subsequence we may keep these choices fixed. Let \(z\) be the limit for the distinguished group.
Deleting only the other selected groups leaves a simple open path \(P\) witnessing the longer connection.
Let \(C\) be the set reachable from \(\Lambda_{n/2}\) after deleting all selected groups.
As before, split the duals of the edge boundary of \(C\) into simple cycles.
Since \(P\) starts in \(C\) and ends outside, it crosses some such cycle \(D\) oddly.
Every intersection occurs at the midpoint of an open bond with a deleted endpoint. Since \(P\) avoids the other selected groups, all intersections tend to \(z\).
Away from the deleted vertices the edges of \(D\) are dual-open.

\emph{Alternating paths.}
Take a small fixed disk about \(z\) in the square of radius \(4B\), disjoint from the other group limits and from both terminal sets. Choose its radius so that the circle meets all lattice paths transversely off their vertices, avoiding a countable exceptional set.
The cycle \(D\) must leave the disk, since it separates the endpoints of \(P\).
Thus inside the disk both curves split into chords. Some pair of chords crosses oddly and hence has alternating endpoints on the circle.

Take an inner disk of radius tending to zero about \(z\) containing all intersections and all vertices of the distinguished group, with several mesh units to spare.
From each of the four chord endpoints follow its chord to the first hit of the inner circle.
These four cuts are disjoint, since the two chords are simple and all their intersections are in the inner disk.
For large \(n\) they alternate between primal open and dual-open cuts, since the other deletions are outside the fixed disk.

\emph{From paths to interfaces.}
Trim the cuts to a common annulus, with inner radius twice that of the inner disk and outer radius between one half and three quarters of the fixed radius. Choose the radii in general position for the interfaces as well. Use the last inner hit before the first outer hit, travelling outwards.
The order is preserved by disjointness and planarity.
In the sector between any two successive cuts, the inner boundary arc has endpoints of opposite colours and hence meets the interfaces an odd number of times.
No interface can cross either cut. Pairing the ends of the interface pieces in the sector therefore gives a strand from the inner to the outer rim.
This produces four disjoint strands with inner endpoints tending to \(z\) and outer endpoints at a fixed positive distance from \(z\).

\emph{Contradiction.}
Choose rational \(M\) large enough for the confining circuit and rational \(\epsilon>0\) small enough for the diameters of the four strands.
After passage to a subsequence each strand belongs to a discrete loop matched to a fixed limit loop. All these limits contain \(z\), so by disjointness they are one loop. By injectivity all four strands then lie on one discrete loop at each index.

Mark their four inner endpoints on its parameter circle.
Each strand extends into one of the two adjacent gaps between marks and reaches its outer endpoint there. A gap can serve at most two strands, so at least two gaps contain outer endpoints.
We can therefore choose two marks such that both arcs between them visit the outer rim.
In parametrizations converging uniformly to the limit loop, pass to a subsequence on which the two parameters converge.
Their limits are distinct, since if they coincided one of the arcs would have vanishing parameter length and hence vanishing diameter.
Both map to \(z\), contrary to simplicity.
\end{proof}

\subsection{The one-arm probability in a wired square}

Let \(m(n)=\phi^1_{\Lambda_n}(0\leftrightarrow\partial\Lambda_n)\).
We need
\begin{equation}\label{eq:wired}
 m(n)=n^{-1/8+o(1)},\qquad m(n)\le C m(2n).
\end{equation}
We give the conversion from the polarization results in \cite[Theorems~1 and~2]{Polar}. The exponent there uses the Gaussian limit of the six-vertex height function, also taken from unrefereed preprints.
At \(J=U=(\log3)/4\) the pair of Ising spins is a four-state colour. In the Ashkin--Teller edge weight
\[
 \exp\bigl(J(\tau_x\tau_y+\tau'_x\tau'_y)+U\tau_x\tau_y\tau'_x\tau'_y\bigr)
\]
equal colours have weight three times that of unequal colours.
In the Edwards--Sokal coupling \cite{ES} this gives \(p=2/3\).
The product \(\tau_0\tau'_0\) equals one on the cluster wired to the fixed \(++\) colour and averages to zero on every other cluster.

Write \(d(t)\) for the one-point function of \cite{Polar}, with spins fixed at graph distance at least \(\lfloor t\rfloor-1\).
The parameter there is \(c=2\), with exponent \(\pi/(16\arcsin(1))=1/8\).
Thus \(d(t)=t^{-1/8+o(1)}\) and \(d(t)\le C d(2t+4)\).
The graph-distance diamonds of radii \(n\) and \(2n\) bracket \(\Lambda_n\).
By wired domain comparison,
\[
 d(2n+1)\le m(n)\le d(n+1)
 \le C^2 d(4n+1)\le C^2 m(2n).
\]
The penultimate inequality uses doubling twice and monotonicity. This proves \eqref{eq:wired}.

\subsection{Joining crossings at a cost independent of the aspect ratio}

\begin{proof}[Proof of \eqref{eq:k}]
In wired \(\Lambda_{8Bn}\), a path from \(0\) to the rim gives both \(H=H(n/2,4Bn)\) and a connection from \(0\) to \(\partial\Lambda_{n/2}\).
By starting at the last visit to the smaller box, \(H\) can be tested outside its induced edges. Given the exterior, the probability of the inner connection is at most \(m(n/2)\) by maximal wiring.
By \eqref{eq:mix} and \eqref{eq:wired},
\[
 \phi(H)\ge h^2\frac{m(8Bn)}{m(n/2)}
 \ge c\frac{m(Bn)}{m(n)}
\]
with \(c>0\) independent of \(B,n\).
For fixed \(B\) this last ratio stays bounded below by doubling. Thus by \eqref{eq:fixed}, for all even \(n\ge n_0(B,k)\),
\begin{equation}\label{eq:block}
 \phi(V_k(n,2Bn))\ge \frac c2\frac{m(Bn)}{m(n)} .
\end{equation}
Only the threshold needs to absorb the dependence on \(B\) in \eqref{eq:fixed}.

We use the circuit and ray construction of Beffara and Nolin \cite[p.~12, the graph \(\Gamma_1\)]{BN} with overlapping annuli.
Fix an even \(s_0\ge n_0(B,k)\) larger than \(2r\), increasing it below if necessary.
Put \(s_i=s_0B^i\) and stop at the first \(j\) with \(s_j\ge R\).
For \(0\le i<j\) require \(V_k(s_i,2s_{i+1})\).
In each overlap \([s_i,2s_i]\), \(0\le i<j\), require \(k\) mutually vertex-disjoint open circuits surrounding \(\Lambda_{s_i}\) strictly between the rims.
Take \(k\) disjoint subannuli of fixed ratios depending only on \(k\). The circuit estimate and positive association give a lower bound \(c_k>0\) per overlap, independent of \(B,i\), once \(s_0\) is large enough.
Finally open every edge of \(\Lambda_{2s_0}\) at a fixed cost \(g(s_0)>0\).
This provides \(k\) disjoint paths from \(\partial\Lambda_r\) to \(\partial\Lambda_{2s_0}\). Extend \(k\) distinct vertices of the inner square normally outwards, choosing one outward normal at each selected corner.

Delete at most \(k-1\) vertices. One initial path survives, as does a crossing of every block and a circuit in every overlap.
Each surviving circuit meets the surviving paths on both sides. Their union therefore gives a connection, which can be trimmed to \([r,R]\). Menger gives \(V_k(r,R)\).
By positive association and \eqref{eq:block},
\[
 \phi(V_k(r,R))\ge
 g(s_0)\left(\frac{c_k c}{2}\right)^j\frac{m(s_j)}{m(s_0)} .
\]
At fixed \(B\), \(\log s_j/\log R\to1\) and \(j/\log R\to1/\log B\). Hence
\[
 \limsup_{R\to\infty}\frac{-\log\phi(V_k(r,R))}{\log R}
 \le \frac18+\frac{\log(2/(c_k c))}{\log B}.
\]
Let \(B\) tend to infinity through even integers.
Conversely, opening all edges of \(\Lambda_r\) connects a crossing to the origin. Positive association and comparison with the wired square give
\(g(r)\phi(V_k(r,R))\le m(R)\).
Together with \eqref{eq:wired} this proves the plane exponent.
Finally, \eqref{eq:mix} applies to \(V_k(r,R)\) in \(\Lambda_{2R}\), giving the same exponent with free boundary.
\end{proof}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}